\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb}
\usepackage[margin=2.2cm]{geometry}
\usepackage[none]{hyphenat}
\usepackage{orcidlink}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue}
\makeatletter
\DeclareRobustCommand{\Udots}{%
  \vcenter{\offinterlineskip\halign{\hbox to .75em{##}\cr
  \hfil.\cr\noalign{\kern.15ex}
  \hfil.\hfil\cr\noalign{\kern.15ex}
  .\hfil\cr\noalign{\kern.25ex}}}}
\makeatother
\providecommand{\udots}{\Udots}

\title{\Large\bfseries Universal $\pm 1$ Congruence Speed Invariant in Any Numeral System}
\author{\Large Marco Rip\`a\,\orcidlink{0000-0002-6036-5541}}
\date{\small 8 December 2025; revised 1 December 2026}

\begin{document}
\maketitle
\thispagestyle{empty}
\begin{center}
\emph{An exact stabilization criterion for the $\pm 1$ congruence speed identity in arbitrary integer radices.}
\end{center}
\medskip

Let $r\geq2$ and let $a>1$, $b\geq1$, $c\geq1$, and $k\geq0$ be integers. Write $\nu_r(c):=\max\{m\geq0:r^m\mid c\}$ and
$\operatorname{rad}(r):=\prod_{p\mid r}p$,
where the product runs over the distinct prime divisors of $r$.

The height-$b$ tetration of $a$ is
\[
{}^{b}a:=\underbrace{a^{a^{\udots^{a}}}}_{b\text{ times}}
\qquad\bigl(\text{e.g., }{}^{4}3=3^{7625597484987}\bigr).
\]
For $b\geq1$, define $s_b:=\max\{s\geq0:{}^{b+1}a\equiv{}^{b}a\pmod{r^s}\}$ and set $s_0:=0$.

The \emph{radix-$r$ congruence speed} at height $b$ is $V_b^{[r]}(a):=s_b-s_{b-1}$. If these values are eventually constant, denote their common value by $V_{\bar b}^{[r]}(a)$, where $\bar b$ is the least corresponding stabilization height.

For every integer $t\geq\nu_r(c)+2$, the original $\pm 1$ identity holds, for each choice of sign and every $k\geq0$, if and only if $\operatorname{rad}(r)\nmid \frac{c}{r^{\nu_r(c)}}$ (see~\cite{RipaDiPietro2026} and~\cite[Theorem~6.1]{Ripa2026}):
\begin{equation}\label{perfect_formula}
\boxed{{V_{\bar{b}}}^{[r]}\!\big((k \cdot r^{t+1}+r^{t-\nu_r(c)} \pm 1)^c\big)=t}\,.
\end{equation}
If $\operatorname{rad}(r)\mid \frac{c}{r^{\nu_r(c)}}$, the congruence speed is eventually periodic but nonconstant, taking the values $t$ and $t+1$. Thus, the identity holds for every $c\geq1$ and every admissible $k,t$ (for either sign) if and only if $r$ is squarefree.

Independently of the criterion in~\eqref{perfect_formula}, the original lower bound~\cite{RipaDiPietro2026} holds for every integer $b\geq2$ and all integers $r\geq2$, $c\geq1$, $k\geq0$, and $t\geq\nu_r(c)+2$:
\begin{equation}\label{general_inequality}
{V_b}^{[r]}\!\big((k \cdot r^{t+1}+r^{t-\nu_r(c)} \pm 1)^c\big)\geq t.
\end{equation}

Two useful special cases, for either choice of sign, are
\begin{equation}\label{simple_identity}
{V_{\bar{b}}}^{[r]}\big(r^t\pm1\big)=t
\qquad(r\geq2,\ t\geq2),
\end{equation}
and, taking $c=r$ and $k=0$,
\begin{equation}\label{identity_reduced}
{V_{\bar{b}}}^{[r]}\big((r^{t-1}\pm1)^r\big)=t
\qquad(r\geq2,\ t\geq3).
\end{equation}
In both cases, and in~\eqref{perfect_formula} whenever $r=\operatorname{rad}(r)$, we have $\bar b\in\{1,2\}$.

\end{document}